\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.18in,textheight=9in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\usepackage{hyperref}
\pdftrailerid{}
\input{glyphtounicode}
\definecolor{ink}{RGB}{22,55,81}
\definecolor{link}{RGB}{13,77,113}
\newcommand*{\Contributor}{Erdit Hoxha}
\newcommand*{\ContributorORCID}{0009-0002-3463-0775}
\newcommand{\PaperTitle}{The worst-case false discovery rate of the Gaussian Benjamini--Hochberg procedure}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={\PaperTitle},pdfauthor={\Contributor},
 pdfsubject={Gaussian probability},
 pdfkeywords={multiple testing, Gaussian dependence, false discovery rate, spiked Wigner model, signed cycles}}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\RR}{\mathbb R}
\newcommand{\FDR}{\operatorname{FDR}}
\newcommand{\FDP}{\operatorname{FDP}}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cG}{\mathcal G}
\newcommand{\cC}{\mathcal C}

\newcommand{\cP}{\mathcal P}
\newcommand{\cW}{\mathcal W}
\newcommand{\LL}{\Lambda}
\newcommand{\Var}{\operatorname{Var}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The worst-case false discovery rate of the\\[4pt]
Gaussian Benjamini--Hochberg procedure\par}
\medskip
{\large\Contributor\par}
{\small\href{https://orcid.org/\ContributorORCID}{https://orcid.org/\ContributorORCID}\par}
\medskip{\small Preprint \enspace$\cdot$\enspace 20 December 2026}
\end{center}

\begin{abstract}
At nominal level $q$, how large can the false discovery rate
of the ordinary Benjamini--Hochberg procedure be when all
test statistics are jointly Gaussian? We construct examples
with false discovery rate at least $10^{-5}q\log(1/q)$ for all
sufficiently small $q$. The dimension may depend on $q$.
All marginal variances are one, the covariance matrix is
positive definite and at least a fraction $1-q$ of the nulls
are true. The result holds for both two-sided and right-sided
testing. Combined with Wei's upper bound, it determines the
order of the supremum and contradicts Conjecture~1 of Lei.
The null counts approximate likelihood ratios at a sequence of
signal strengths approaching the critical value in a spiked
Wigner model. Products along simple cycles distinguish a
logarithmic number of these strengths. To make the procedure
select a suitable threshold we use groups of Gaussian
alternatives with different means and shared noise. All means
and covariances are fixed before sampling.
\end{abstract}

\section{The result}\label{sec:result}
Let $\phi$ be the standard normal density and $Q$ its upper
tail function. Let $Z\sim N_m(\mu,\Sigma)$, where $m\ge1$,
$\mu\in\RR^m$, $\Sigma\succeq0$ and $\Sigma_{ii}=1$ for every $i$.
We consider the two conventions
\[
\begin{array}{c|c|c}
 &\text{true null}&p\text{-value }P_i\\ \hline
\text{two-sided}&\mu_i=0&2Q(|Z_i|)\\
\text{right-sided}&\mu_i\le0&Q(Z_i).
\end{array}
\]
At nominal level $q$, the Benjamini--Hochberg procedure
\cite{BH} takes the largest $k$ such that $P_{(k)}\le kq/m$,
or zero if there is no such $k$. Write $R$ for this number
and $V_0$ for the number of true nulls rejected at $qR/m$.
The false discovery rate is
$\FDR=\E\FDP$, where $\FDP=V_0/(R\vee1)$.

\begin{thm}\label{th:result}
For either convention, there are absolute $C,q_0>0$
such that for $0<q<q_0$,
\begin{equation}\label{eq:order}
 10^{-5}\,q\log(1/q)\ \le\
 \sup_{m,\mu,\Sigma}\FDR
 \ \le\ C\,q\log(1/q).
\end{equation}
The lower bound also holds with $\Sigma$ positive definite,
all true-null means zero, all false-null means strictly positive,
and at least $(1-q)m$ true nulls.
\end{thm}

The dimension in the supremum may depend on $q$.
For the upper bound, Wei \cite[Theorem~2.1]{Wei} gives
$\Prob(\FDP\ge x)\le\min\{1,2e q/x\}$ for $0<x\le1$,
even with arbitrary alternative $p$-values. Integration
gives $\FDR\le 2e q[1+\log(1/(2e q))]$ when $2e q<1$.
We prove the lower bound. In particular the supremum
divided by $q\sqrt{\log(1/q)}$ tends to infinity.

\subsection{Background and the role of the alternatives}
Su \cite[p.~24]{Su} asked whether the worst Gaussian FDR
tends to zero as $q\downarrow0$. Wei's upper bound answers
this question affirmatively. The rate of convergence can
be much slower than $q$. For two-sided tests Dobriban
\cite{Dobriban} showed that the FDR can exceed the nominal
level at $q=0.01$. For both conventions,
Lei \cite{Lei} gave Gaussian examples with false discovery rate
of order $q\sqrt{\log(1/q)}$ and proposed asymptotic equivalents
of that order for the unrestricted problem. See Conjecture~1
of version~4. Wei \cite[Table~1 and Theorem~2.2]{Wei} recorded
the gap in the Gaussian means model and proved the logarithmic
order when the false-null $p$-values can depend arbitrarily on
the true-null observations.
Meng \cite[Theorem~2]{Meng} obtained the leading coefficient
one with centered Gaussian true nulls and arbitrary alternatives.
We obtain the logarithmic order when every score, including
each alternative, is a fixed affine function of independent
standard normals.

Our construction produces several widely separated possible
rejection thresholds. Conditional on a Gaussian vector $W$,
the null count at threshold $j$, relative to its unconditional
expectation, is close to a likelihood ratio $\LL_{s_j}(W)$.
Each of these ratios has expectation one.
The question is whether a large ratio can coincide with the
threshold actually selected by the procedure. We will arrange
both of the following.
\begin{enumerate}
\item Each of $J\asymp\log(1/q)$ ratios has a set $A_j$ on
which it dominates the others, with
$\E[\LL_{s_j}(W)\ind_{\{W\in A_j\}}]\ge 1/2$.
\item Given $W\in A_j$, the conditional probability that the
procedure selects a score in a short interval about the $j$th
target has limit inferior at least $9/10$ as $m\to\infty$. We
force a crossing there and rule out every earlier crossing.
\end{enumerate}
For the first assertion we use signed cycles
\cite{SK,Cycles,Bipartite} in a spiked Wigner experiment
\cite{Wigner}. We give estimates
for the growing cycle lengths used here. The second assertion
uses a finite collection of alternatives repeated at
different scores. Section~\ref{sec:windows} explains how
taking a maximum over these scores can favor points
\emph{inside} a small box.

\subsection{Real thresholds}
Use $p(y)=2Q(y)$ or $p(y)=Q(y)$ according to the convention.
Throughout the proof $q<1/2$. Put
\[
 u=p^{-1}(q),\qquad x_k=p^{-1}(qk/m),\qquad
 M(y)=mp(y)/q .
\]
At $y\ge u$ let $N(y)$ count observations with $|Z_i|\ge y$
or $Z_i\ge y$ as appropriate. Denote the counts for the true
and false nulls by $N_0(y)$ and $N_1(y)$.
If $N(y)\ge M(y)$, the integer $N(y)$ is a passing rank,
since $x_{N(y)}\le y$. Conversely, if $R>0$, then
$N(x_R)=R=M(x_R)$ by maximality, including in the
presence of ties. Consequently
\begin{equation}\label{eq:rule}
 x_R=\min\{y\ge u:N(y)\ge M(y)\},\qquad
 \FDP=q\,\frac{N_0(x_R)}{mp(x_R)}\quad(R>0).
\end{equation}
In particular only thresholds \emph{below} a proposed crossing
can move the selected score further to the left.

\section{A family of distinguishable Gaussian shifts}\label{sec:cycles}
For a positive integer $n$, take five copies of the complete
graph on $n$ vertices. Put $d=5\binom n2$. The coordinates of
$W\in\RR^d$ correspond to edges, including the copy index.
Let $\cP_0$ be standard Gaussian measure on this space.

In each copy take independent uniform signs $\sigma_a$ for
vertices $a$, independently between copies. Take one further
independent uniform sign $\xi$ common to the five copies.
Form a random vector $v$ with entries
\[
        v_{ab}=\frac{\xi\sigma_a\sigma_b}{\sqrt n}
                 \qquad(1\le a<b\le n)
\]
in the corresponding copy. This distribution is symmetric,
has finite support and satisfies $\|v\|^2=B^2=5(n-1)/2$.
For $0\le s<1$ write $\cP_s$ for the law of $G+sv$,
where $G\sim\cP_0$ is independent of $v$. Its density
relative to $\cP_0$ is
\begin{equation}\label{eq:lik}
   \LL_s(w)=\E_v\exp\{s v\cdot w-s^2 B^2/2\}.
\end{equation}

\begin{lem}\label{le:cells}
For large $n$ there are $J\ge c\log n$ numbers
$1/2<s_1<\cdots<s_J\le1-n^{-1/7}$ and compact sets
$A_j\subset\{\|w\|\le n^2\}$ with
\begin{align}
   \cP_{s_j}(A_j)&\ge 1/2,                                      \label{eq:mass}\\
   \LL_{s_j}(w)&\ge e\LL_{s_k}(w) \quad(w\in A_j,\ k\ne j),      \label{eq:wins}\\
   \max_{0\le t\le s_J+1/n}\LL_t(w)&\le n^4
                           \quad(w\in\textstyle\bigcup_j A_j). \label{eq:cap}
\end{align}
For $j\ne k$, $w\in A_j$ and $w'\in A_k$,
$\|w-w'\|_\infty\ge n^{-2}$.
\end{lem}

\subsection{The second moment}
If $v'$ is an independent copy of $v$, Gaussian integration
gives
\begin{equation}\label{eq:second}
 \E_0\LL_s(W)^2=\E_{v,v'} e^{s^2 v\cdot v'}
            \le e^{5/2}(1-s^2)^{-5/2}.
\end{equation}
Indeed, in one copy the inner product is
$\xi\xi'((\sum_{a=1}^n\tau_a)^2/n-1)/2$
with independent uniform signs $\tau_a$.
For the plus sign, introduce a standard normal $Z$ to bound
\[
 \E\exp\left(\frac{s^2}{2n}\Big(\sum_a\tau_a\Big)^2\right)
      =\E\cosh(sZ/\sqrt n)^n
      \le \E e^{s^2Z^2/2}=(1-s^2)^{-1/2}.
\]
For the minus sign use $e^{s^2/2}$ as an upper bound in
that copy. Conditional on $\xi,\xi'$ the five calculations
factor.

\subsection{Testing two strengths with a sum over cycles}
In one copy let $\cC_\ell$ be the undirected simple cycles
of length $\ell$, counted once without a distinguished
starting point. For a set $I$ of even lengths in
$[4,n^{1/7}]$ define
\[
    T_I(W)=\sum_{\ell\in I} n^{-\ell/2}
              \sum_{C\in\cC_\ell}\ \prod_{a b\in C} W_{ab}.
\]
For a single length $\ell$ this is the statistic $C_{n,\ell}$
of Banerjee \cite[Definition~3.1]{SK} divided by $2\ell$,
since we count each cycle once.
We claim that, uniformly in $s\in[0,1)$ and $I$,
\begin{align}
   \E_s T_I &=\sum_{\ell\in I}\frac{(n)_\ell}{n^\ell}
                                     \frac{s^\ell}{2\ell},
                                                            \label{eq:tmean}\\
   \Var_s T_I&\le C\sum_{\ell\in I}\frac1\ell+o(1),          \label{eq:tvar}
\end{align}
where $(n)_\ell=n(n-1)\cdots(n-\ell+1)$.
These formulas also hold conditionally on all signs.
Multiplying each entry by its two vertex signs and by
$\xi$ leaves every even cycle product unchanged. Thus the
conditional distribution of $T_I$ is the same as for
independent normals of mean $s/\sqrt n$ and variance one.
The number of cycles is $(n)_\ell/(2\ell)$, giving
\eqref{eq:tmean}.

We include the overlap estimate for \eqref{eq:tvar}.
A single length $\ell$ contributes at most
$(1+1/n)^\ell/(2\ell)$ from pairs of identical cycles.
Edge-disjoint cycles have zero covariance, even if they
share vertices. Consider two distinct cycles of lengths
$\ell,k$ sharing $r>0$ edges. The shared edges form $a$
disjoint nonempty paths with $r+a$ vertices, since a whole
cycle inside another simple cycle would give equality.
The absolute covariance, including the two normalizing
powers of $n$, is at most
\begin{equation}\label{eq:cov}
       n^{-(\ell+k)+r}(1+1/n)^r .
\end{equation}
This follows by taking a second moment on each shared
edge and the mean on every other edge, and using
nonnegativity of the means after the sign change.

Write $L=\lfloor n^{1/7}\rfloor$. For fixed $\ell,k,r,a$
the number of ordered pairs is at most
\[
             n^\ell (2L^3)^a n^{k-r-a}.
\]
To see this, write both cycles as cyclic sequences with
a start and an orientation, overcounting if necessary.
Order the shared paths by their starting positions in the
first sequence. For each path specify that position and its
length, then a starting position and orientation in the
second sequence. This allows every ordering there.
There are at most $2L^3$ choices per path. In any valid
description $r+a$ positions in the second sequence have
been fixed. Fill the others arbitrarily, allowing isolated
common vertices.
Multiplying by \eqref{eq:cov} and summing over $\ell,k,r$
and $a\ge1$ gives at most
\[
          C L^3\sum_{a\ge1}(2L^3/n)^a=O(L^6/n)=o(1).
\]
This proves \eqref{eq:tvar}.

\subsection{\texorpdfstring{Proof of Lemma~\ref{le:cells}}{Separation of the Gaussian shifts}}
Use $K=200$ and set
\[
 J=\left\lfloor\frac{\log n}{7K}\right\rfloor,\qquad
                   s_j=1-e^{-jK},\quad 1\le j\le J.
\]
For $j<k$ let $I$ consist of exactly the even integers in
\[
          [\exp(jK+4),\ \exp(kK-4)] .
\]
For these lengths, $s_j^\ell\le\exp(-e^4)$
and $s_k^\ell\ge1-e^{-4}$. Also
$(n)_\ell/n^\ell=1+o(1)$ uniformly, by $\ell^2/n=o(1)$.
Write $r=k-j$. Integral comparison on the even integers gives
\[
 D_I=\sum_{\ell\in I}\frac1{2\ell}
       \ \ge\ \frac{rK-8}{4}-1\ \ge\ .23 r K .
\]
For example, after writing $\ell=2a$, sum $1/(4a)$
using the integral from the first integer to one past
the last. Rounding the lower limit loses less than one.
Thus \eqref{eq:tmean} gives a mean difference at least
$.95 D_I$ for all sufficiently large $n$.
The proof of \eqref{eq:tvar} gives variance at most
$1.1 D_I$ under either hypothesis, since the identical
pairs contribute at most $(1+1/n)^L D_I$.
Comparing $T_I$ with the midpoint of the two expectations
has error at most
\[
           \frac{4(1.1)}{.95^2 D_I}\le\frac{24}{rK}
\]
by Chebyshev's inequality. The five tests are conditionally
independent given the signs and the conditional bounds are
the same. For a majority to err, some triple must err.
Hence both error probabilities are at most $10(24/(rK))^3$.

Use this test to define $B_{jk}$, the region where the vote
chooses $j$ over $k$, for either order of the indices. Then
\[
 \cP_{s_j}(\LL_{s_j}<e\LL_{s_k})
 \le\cP_{s_j}(B_{jk}^c)+e\cP_{s_k}(B_{jk})
 \le 10(1+e)\left(\frac{24}{|k-j|K}\right)^3.
\]
Since $\sum_{r\ge1}r^{-3}\le 1+\int_1^\infty x^{-3}\dd x=3/2$,
summing over $k\ne j$ costs at most
$30(1+e)(24/K)^3<1/4$, uniformly in $j$.

It remains to impose the common cap and norm bound.
Under every $\cP_{s_j}$ the second moment of $\|W\|$ is
$O(n^2)$, so the norm cutoff costs $O(n^{-2})$.
On its ball,
\[
  |\partial_t\log\LL_t(w)|\le B\|w\|+tB^2\le C n^{5/2}
                 \quad(0\le t\le s_J+1/n<1).
\]
A mesh of step at most $n^{-3}$ on $[0,s_J+1/n]$
with $O(n^3)$ points therefore detects any violation
of \eqref{eq:cap} at level $n^4/2$.
By Cauchy--Schwarz and \eqref{eq:second},
$\E_{s_j}\LL_t\le C n^{5/14}$ throughout this range.
Markov's inequality and the union bound on the grid give
a cost of $O(n^{3+5/14-4})=o(1)$.
Let $A_j$ consist of all points in the closed ball satisfying
\eqref{eq:wins} and \eqref{eq:cap}. These are compact sets
of the required mass. Finally $\|\nabla\log\LL_s\|\le B$
by \eqref{eq:lik}. Between $A_j$ and $A_k$ the log ratio
changes by at least two, so the Euclidean separation is
at least $1/B$ and the maximum-norm separation is at least
$1/(B\sqrt d)>n^{-2}$ for large $n$.
\hfill$\square$

\section{A target for Gaussian alternative counts}\label{sec:windows}

We give a separate construction for the alternatives.
Here $d$ is any fixed positive integer. The dimension, the
level $q$, and all accuracy parameters are held fixed while
a large score $X$ tends to infinity.
Let $W\sim N_d(0,I_d)$, let $\cW$ be a compact subset of $\RR^d$,
let $\cC\subset\cW$ be a nonempty finite set of centers,
and fix $a>0$ such that
\[
                  a\|w-c\|_\infty\le1
             \qquad(w\in\cW,\ c\in\cC).
\]
For a positive constant $A$ put
\begin{equation}\label{eq:target}
 H_c(w)=A\left[(2d-1)e^2+e^{-a\|w-c\|_\infty}\right],
       \qquad H(w)=\max_{c\in\cC} H_c(w).
\end{equation}
The constant part will allow a small but strictly positive
difference in height between the center of a box and its
exterior.

A weighted list will mean a finite family of Gaussian scores
$Y_h$ with deterministic weights $\omega_h\ge0$.
The scores are affine functions of the standard Gaussian
vector $W$ and a family of independent standard normals
independent of $W$.
Write $\mathcal E(Y,y)$ for $|Y|\ge y$ or $Y\ge y$
according to the testing convention. Define
\[
     F_X(y,w)=\frac{q}{p(y)}
          \sum_h\omega_h\ind_{\mathcal E(Y_h,y)}
                     \quad\text{with }W=w .
\]
Thus a weight is a fraction of the eventual test population.
It will be implemented by copies, with no change to the
testing procedure.

\begin{prop}\label{pr:target}
Fix $0<q<1/2$, the data in \eqref{eq:target},
$\eta>0$ and $0<\delta<1$. There are $C_*<\infty$
and, for all sufficiently large $X$, weighted lists with
unit marginal variances, positive means, and
$\sum_h\omega_h\to0$ as $X\to\infty$, with the following
property. With probability at least $1-\delta$ over the
additional Gaussian variables, simultaneously for
$w\in\cW$,
\begin{align}
 \left|\sup_{|y-X|\le C_*/X} F_X(y,w)-H(w)\right|
                     &\le\eta ,                              \label{eq:targetnear}\\
 \sup_{\substack{y\ge u\\|y-X|> C_*/X}} F_X(y,w)
                     &\le\eta .                              \label{eq:targetfar}
\end{align}
There is a finite deterministic set of scores in this interval,
of the form $X+r_i/X$, at one of which $F_X(y,w)\ge H(w)-\eta$.
The index $i$ may depend on $w$ and the additional normals.
\end{prop}

\subsection{Why a maximum over thresholds helps}

For a center $c$ let $h=a\|w-c\|_\infty$.
At a scalar input $t$ consider two lists of offsets.
List I consists of the $2d$ numbers
$\pm a(w_i-c_i)$, $1\le i\le d$.
List II consists of $2d-1$ copies of the number 2.
Let $n_{\mathrm I}(t)$ and $n_{\mathrm{II}}(t)$ count
the offsets making $t+\text{offset}\ge0$.
Since $0\le h\le1$,
\begin{equation}\label{eq:max}
 \max\{n_{\mathrm I}(t),n_{\mathrm{II}}(t)\}
   =(2d-1)\ind_{\{t\ge-2\}}+\ind_{\{t\ge h\}} .
\end{equation}
Below $-2$ both lists give zero. From $-2$ onwards
the second list supplies $2d-1$ and the first improves
this exactly when all its offsets pass.
Integration against $e^{-t}\,\dd t$ and multiplication by
$A$ give $H_c(w)$.

The observation \eqref{eq:max} is useful only if the
larger count can be realized in a fixed Gaussian model.
For this we use many additional normal variables, called
$G_b$ below. A small number of them can affect the count at a
specified threshold. We assign their indices in advance to
a finite number of classes. With high probability the relevant
indices lie in different classes. We include a separate score
level for every assignment of the two lists to the classes,
with a separate choice at each of several offsets.
One of these levels realizes every desired choice at once.
An upper bound using \eqref{eq:max} controls \emph{all}
the levels on the same event. A further estimate prevents
the levels from contributing appreciably to one another.

\subsection{A uniform count for the common normal variables}
The next lemma makes the exponential integral precise. We
also need decay to the left, which is why $\beta$ is
strictly less than one.

\begin{lem}\label{le:count}
For $\eps,\delta\in(0,1/4)$ there are a positive integer $L$,
$3/4<\beta<1$, a positive integer $P$ and a number $T>4$
with the following property. Take
\[
 m_X'=\left\lfloor X/\phi(\beta X)\right\rfloor,\qquad
   T_b=X(G_b-\beta X),\quad 1\le b\le m_X',
\]
with independent standard normals $G_b$. Assign the indices
deterministically to $P$ classes with sizes differing by
at most one. Put
\[
 D_X(t)=\#\{b:T_b\ge t\},\qquad
 U_X(v)=\frac1L\sum_{\ell=1}^L
                  e^{v-\ell}D_X(v-\ell).
\]
For all sufficiently large $X$, the following conditions
hold together with probability at least $1-\delta$.
\begin{enumerate}
\item $\max_b|G_b|\le\beta X+T/X$.
The indices with $T_b\ge-L-4$ have distinct classes.
\item $U_X(v)\le1+\eps$ for all $v\in\RR$ and
$U_X(v)\ge1-\eps$ for $|v|\le3$.
\item Writing $\lambda=1-\beta>0$, we have
$U_X(v)=0$ for $v>L+T$ and
$U_X(v)\le 2 e^{\lambda v}$ for $v\le-T$.
\end{enumerate}
\end{lem}
\begin{proof}
The expected counting measure of the $T_b$ has density
\begin{equation}\label{eq:intensity}
 c_X e^{-\beta t-t^2/(2X^2)},\qquad
  c_X=m_X'\phi(\beta X)/X\le1,\qquad c_X\longrightarrow1 .
\end{equation}
Thus $\E D_X(t)\le B_\beta(t):=e^{-\beta t}/\beta$,
with convergence to this bound uniformly on any fixed
compact interval for fixed $\beta$. This follows by
integrating \eqref{eq:intensity} and dominated convergence.

Here are the choices in order. Use
$\eps_0=\eps/100$ and a regular mesh of spacing
$\eps_0$ on the negative half-line. For any $3/4<\beta<1$,
at a mesh point $t$,
\[
  \Prob\left\{|D_X(t)-\E D_X(t)|>\eps_0 B_\beta(t)\right\}
       \le \eps_0^{-2}/B_\beta(t)
\]
by the binomial variance bound. Choose $T$ large enough
that the sum of these bounds for $t\le-T+1$ is less than
$\delta/5$, uniformly in $\beta$. Increase $T$ so
$2B_\beta(T)<\delta/5$. Symmetry and the union bound
then give the required maximum bound except with
probability $\delta/5$. By Markov's inequality choose
$C_T$ so $D_X(-T)\le C_T$ except with probability
$\delta/5$, again uniformly in $\beta$.

Choose $L$ so large that
\[
        (2T+3)(1+C_T e^T)/L<\eps/10 .
\]
Next take $\beta<1$ close enough to one that throughout
$[-L-5,0]$,
\[
           |e^t B_\beta(t)-1|<\eps/10,\qquad
                                1/\beta<1+\eps/10 .
\]
By monotonicity between consecutive mesh points,
on the mesh event and for large enough $X$,
\begin{align*}
 D_X(t)&\le(1+4\eps_0) B_\beta(t) &&(t\le-T),\\
 D_X(t)&\ge(1-4\eps_0) B_\beta(t) &&(-L-3\le t\le-T).
\end{align*}
For the second line use the compact convergence above on
the finitely many required mesh points.
In $U_X(v)$, at most $2T+3$ summands have $v-\ell$
in $[-T,T]$ and each such term before division by $L$
is at most $C_T e^T$. Larger arguments give zero.
At arguments $t\le-T$ the terms are bounded by
$(1+4\eps_0)e^{\lambda t}/\beta$.
These estimates prove the upper bounds. When $|v|\le3$
no arguments exceed $T$ and all but at most $2T+3$
terms are at least $(1-4\eps_0)(1-\eps/10)$, which
gives the lower bound.

Finally, for fixed $L,\beta$ the expected number of
pairs in the same class with both $T_b\ge-L-4$ is at
most $B_\beta(-L-4)^2/P$ for all sufficiently large $X$.
Indeed there are at most $(m_X')^2/P$ pairs to test and
each has probability at most $(B_\beta(-L-4)/m_X')^2$.
Choose $P$ so this bound is less than $\delta/5$.
\end{proof}

\section{Realizing the alternative counts}\label{sec:realization}
We prove Proposition~\ref{pr:target}. All parameters in that
proposition except $X$ are fixed. We can decrease $\eta$
and $\delta$ if necessary. Choose $\eps>0$ so small that
\begin{equation}\label{eq:eps}
   \eps<1/10,\qquad 10\eps\big(1+A[(2d-1)e^2+1]\big)<\eta .
\end{equation}
Apply Lemma~\ref{le:count} with this $\eps$ and failure
probability smaller than $\delta/2$. Use the balanced assignment
$p_b=1+((b-1)\bmod P)$ for the class of index $b$.

\subsection{A finite deterministic list}
Index the score levels by all pairs $(c,f)$, where
$c\in\cC$ and
\[
 f:\{1,\ldots,P\}\times\{1,\ldots,L\}
               \longrightarrow\{\mathrm I,\mathrm{II}\}.
\]
Order these pairs arbitrarily, using indices $i=1,\ldots,M_*$
with $M_*=|\cC|\,2^{PL}$. Write $c_i,f_i$ for the associated
center and assignment. Let $r_i=(i-1)D_*$, with spacing
$D_*$ chosen below, independent of $X$. We use the same
$G_b$ at all these levels.

For each $i,b,\ell$ form the rows of the list
$f_i(p_b,\ell)$. A row is specified by $(v,c_0)$.
For list I take $(\pm a e_j,0)$ for $1\le j\le d$,
using the coordinate vectors of $\RR^d$.
For list II take $2d-1$ copies of $(0,2)$.
Define $\rho_v=\sqrt{1-\|v\|^2/X^2}$. The score and the
weight of each such row are
\begin{align}
 Y&=\rho_vG_b+\frac{v\cdot W}{X}
       +(1-\beta\rho_v)X+
       \frac{r_i+\ell+c_0-v\cdot c_i}{X},                    \label{eq:row}\\
 \omega&=\frac{p(X)}{q}\,\frac{A}{L}e^{-r_i-\ell}.          \label{eq:weight}
\end{align}
Each score has variance one.
Its mean is positive for large $X$ because $1-\beta>0$.
The total weight is at most a fixed multiple of
$m_X' p(X)/q$, which tends to zero by $\beta<1$.
In particular the very large number of assignments is fixed
before this limit.

At $W=w$ the exact height in units of $1/X$ is
\begin{equation}\label{eq:rowid}
 X(Y-X)=r_i+\ell+c_0+v\cdot(w-c_i)+\rho_v T_b.
\end{equation}
For a real $z$ write $y=X+(r_i+z)/X$.
At this $y$, replacing $\rho_v T_b$ by $T_b$ in
\eqref{eq:rowid} would give the counts in
\eqref{eq:max} at $t=T_b+\ell-z$.
We next bound the effect of that replacement and of the
normalization by the exact Gaussian tail.

\subsection{The estimate on any fixed interval of heights}
Write $F_{Xi}$ for the contribution of level $i$ to $F_X$.
For any fixed bound on $|X(y-X)|$ we have
\begin{equation}\label{eq:ratio}
 \frac{p(X)}{p(y)}=e^{r_i+z}(1+o(1)).
\end{equation}
This is uniform by the normal hazard bounds
$t\le\phi(t)/Q(t)\le t+1/t$ for $t>0$.
On the event of Lemma~\ref{le:count}, all the scores
\eqref{eq:row} satisfy
\[
       Y\ge(1-2\beta)X-O(1/X)>-y
\]
on this interval for large $X$. Thus there are no extra
passes from the opposite sign.

Uniformly on the interval, a row passing at $z$ would
also pass with $T_b$ in place of $\rho_v T_b$ at $z-\eps$.
Conversely a row passing with $T_b$ at $z+\eps$ passes
the original test at $z$. In fact the inequality to
check is $\rho_v T_b\ge z-\ell-c_0-v\cdot(w-c_i)$.
After division by $\rho_v$ the right side changes
by $o(1)$ uniformly, since it is bounded and there are
finitely many choices for $i,\ell,v,c_0$. This argument
requires no uniform approximation of $T_b$ over all indices.

Put $h_i=a\|w-c_i\|_\infty$. From \eqref{eq:weight},
\eqref{eq:ratio} and the maximum in \eqref{eq:max},
\begin{equation}\label{eq:upperlevel}
 F_{Xi}(y,w)\le (1+o(1))Ae^\eps
  \left[(2d-1)e^2 U_X(z-\eps-2)
        +e^{-h_i} U_X(z-\eps+h_i)\right].
\end{equation}
For example the first term uses
$T_b\ge z-\eps-2-\ell$, multiplied by $e^{z-\ell}$.
The bound is at most $(1+4\eps)H_{c_i}(w)$ for large
$X$ by Lemma~\ref{le:count}.

For the lower estimate fix $c$ and $w$. At $z=0$ in the
comparison with $T_b$, consider each pair $b,\ell$ for
which the maximum in \eqref{eq:max} at $T_b+\ell-\eps$
is positive. Choose a maximizing list for each such pair.
Only indices with $T_b\ge-L-4$ can occur, and they have
distinct classes. There is therefore an
assignment $f$ making all these choices together, regardless
of how the remaining entries of $f$ are filled.
The associated level $i$ has $c_i=c$.
At $y=X+r_i/X$ the lower comparison yields
\begin{align}
 F_{Xi}(y,w)&\ge (1-o(1))Ae^{-\eps}
       \left[(2d-1)e^2 U_X(\eps-2)
                  +e^{-h_i} U_X(\eps+h_i)\right] \notag\\
            &\ge (1-4\eps)H_c(w).                          \label{eq:lowerlevel}
\end{align}
The arguments of $U_X$ have absolute value at most three.
The model contains the levels for every $f$ before the
variables are observed. The sample determines which level
witnesses \eqref{eq:lowerlevel}.

\subsection{Separating the levels}
On any fixed interval of heights, the right side of
\eqref{eq:upperlevel} vanishes for $z>L+T+4$.
For $z<-T-4$ it is at most $C e^{\lambda z}$, where
$\lambda=1-\beta$. For this estimate we bound $1+o(1)$ by
two. Thus $C$ depends only on $A,d$, although the required
size of $X$ can depend on the interval and the spacing.
Let $D_*>2(L+T+5)$ be large enough that
\[
       C\sum_{k=0}^\infty e^{-\lambda(k+1/2)D_*}<\eps .
\]
For each height $X(y-X)$ in the interval, choose a nearest
$r_i$ if its distance is at most $D_*/2$, breaking ties
arbitrarily. Every remaining level is at distance at least
$D_*/2$. Those to the left contribute zero and those to the
right contribute at most $\eps$ in total by the geometric sum.
These estimates apply to all levels if none was chosen.
Consequently on a fixed interval containing all $r_i$ in
the height coordinate, the supremum of $F_X$ lies between
$(1-4\eps)H(w)$ and $(1+4\eps)H(w)+\eps$.
Both comparisons are uniform in $w\in\cW$.

\subsection{Uniform control away from the levels}
On the same event $|Y|\le X+(r_{M_*}+L+T+3)/X$
for $w\in\cW$, by \eqref{eq:row} and the maximum
bound on $|G_b|$. This disposes of larger scores.

We give a separate bound down to $u$. Here all constants
may depend on the finite collection of levels and its
spacing. The inequality
\[
          \sup_{w\in\cW}|Y|\le |G_b|+\lambda X+C_1/X
\]
holds for a fixed $C_1$. For $0\le h\le X(X-u)$ set
$y=X-h/X$. A random envelope bounding every $F_X(y,w)$ is
\[
   C_2\frac{p(X)}{p(y)}
       \#\{b: |G_b|\ge y-\lambda X-C_1/X\}.
\]
Its expectation is at most
\begin{equation}\label{eq:far}
 C_3\frac{1+y}{1+(y-\lambda X)_+}
  \exp\left\{
      \frac{y^2-X^2+\beta^2X^2-(y-\lambda X)_+^2}{2}
      \right\}.
\end{equation}
Indeed $m_X'\le C X e^{\beta^2X^2/2}$ and
$Q(t)$ lies between positive constant multiples of
$e^{-t^2/2}/(1+t)$ on $t\ge0$. The $C_1/X$ shift changes
these estimates by at most a fixed factor.
For $y\ge\lambda X$ the exponent is $-\lambda h$.
For $0\le y<\lambda X$ it is
$-\lambda h+(\lambda X-y)^2/2\le-\lambda h/2$,
since $(\lambda X-y)^2\le\lambda X(X-y)$.
The prefactor ratio is bounded for $y\ge 2\lambda X$.
Below $2\lambda X$ it is $O(1+X)$, which is absorbed
by a further decrease in the exponential rate since
$h\ge (1-2\lambda)X^2$.
The expectation is thus at most $C_4 e^{-\lambda h/4}$.

For $h$ in a unit interval use the count at the right
endpoint and the multiplier $p(X)/p(y)$ at the left,
truncating the last interval at $X(X-u)$.
The hazard bound on $[u,X]$ shows that the multiplier
changes by a factor of at most $\exp(1+1/(uX))$ on each interval.
By summing the expectation estimates, the expected
supremum of this envelope for $h\ge C_*$ is bounded by
$C_5 e^{-\lambda C_*/4}$ for $C_*$ a positive integer.
Choose $C_*>r_{M_*}+L+T+4$ so large that Markov's
inequality gives a cost less than $\delta/2$ for exceeding
$\eta$ there. This fixes the compact interval used above,
$|X(y-X)|\le C_*$. We are now free to take $X$ sufficiently
large for all the estimates on it. Together with
\eqref{eq:eps}, this proves Proposition~\ref{pr:target}.
\hfill$\square$

\section{The finite Gaussian testing problem}\label{sec:finish}

\subsection{Null counts as likelihood ratios}
For fixed $n$ take the vector distribution in
Section~\ref{sec:cycles}. Use a deterministic collection
of vectors in the proportions of that distribution.
These vectors are fixed before sampling. The randomness in
$v$ used to define \eqref{eq:lik} only specifies the proportions.
A null observation with vector $v$ is
\begin{equation}\label{eq:null}
          Z_v=\frac{v\cdot W}{S}
              +\sqrt{1-B^2/S^2}\,E ,
\end{equation}
where $S>B$ and each observation, including each copy,
has its own independent standard normal $E$.
These normals are independent of $W$ and the additional
variables used for the alternatives. For a fixed $w$
let $P_S(y,w)$ be the passing probability of \eqref{eq:null}
given $W=w$, averaged over $v$ in its stated proportions.
For fixed $n,q$, as $S\to\infty$ we have
\begin{equation}\label{eq:nullconv}
 \frac{P_S(y,w)}{p(y)}=(1+o(1))\LL_{y/S}(w)
 \quad (u\le y\le S,\ \|w\|\le n^2),
\end{equation}
where the formula in \eqref{eq:lik} is used also at $t=1$.
For one right tail the conditional standardized threshold is
$y+\Delta=(y-v\cdot w/S)/\sqrt{1-B^2/S^2}$,
where $\Delta=O_n(S^{-1})$ on this range.
Integration of the normal hazard gives
\[
 \log\frac{Q(y+\Delta)}{Q(y)}
 =-y\Delta+o(1)=\frac yS v\cdot w
                    -\frac{y^2}{2S^2}B^2+o(1)
\]
uniformly, since $u>0$. For two tails average the
ratios for $v$ and $-v$. Symmetry of the vector distribution
gives \eqref{eq:nullconv} in either case.

\subsection{Choosing the target heights}
Take
\[
       n=\lfloor q^{-1/13}\rfloor,\quad
       \alpha=n^{-8},\quad
       \cW=\{w:\|w\|\le n^2\},\quad a=n^{-3}.
\]
Use the sets and numbers in Lemma~\ref{le:cells}.
For each $j$ choose a finite set $\cC_j\subset A_j$
such that every $w\in A_j$ has a center at maximum-norm
distance at most $n^{-3}$. Take
\[
         A=\big[(2d-1)e^2+1-\tfrac14 n^{-5}\big]^{-1}
\]
in \eqref{eq:target}, and denote the resulting target for $\cC_j$ by $H_j$.
The offset condition is satisfied since
$a\|w-c\|_\infty\le 2/n$. By construction, for $w\in A_j$,
\begin{equation}\label{eq:margins}
     H_j(w)\ge1+10\alpha,\qquad
     H_k(w)\le1-10\alpha\quad(k\ne j)
\end{equation}
for large $n$. Indeed the exponent in the last term
of \eqref{eq:target} has absolute value at most $n^{-6}$
at the nearest correct center and at least $n^{-5}$
at every wrong center. Use $1-e^{-t}\ge t/2$ for
$0\le t\le1$ and $d=O(n^2)$.
The gap in either direction is at least a positive
absolute multiple of $n^{-7}$.

\subsection{Combining the lists}
Hold $q$ and hence $n$ fixed. For each $j$ apply
Proposition~\ref{pr:target} with
\[
      X_j=s_j S,\qquad \eta=\alpha/(2J),\qquad
                       \delta=1/(10J).
\]
Use independent additional variables in these applications
and the same $W$ everywhere. Write
$I_j=[X_j-C_{*j}/X_j,X_j+C_{*j}/X_j]$
for the intervals of the proposition. They are disjoint,
in increasing order, and contained in $[u,S]$ for all
large enough $S$. Denote the total weighted alternative
count, with the multiplier $q/p(y)$, by $F(y,w)$.
The union bound gives an event $\cG$, independent of $W$,
of probability at least $9/10$ on which the following holds
simultaneously for all $j$ and $w\in A_j$.
\begin{align}
  &F(y,w)\ge 1+9\alpha\quad
                      \text{at some } y\in I_j,                \label{eq:hi}\\
  &F(y,w)\le 1-9\alpha\quad
                      (u\le y<\min I_j).                        \label{eq:lo}
\end{align}
For the second line at most one earlier interval contains
$y$. Its contribution is at most $1-10\alpha+\eta$.
All others are bounded by $\eta$ each.
If no interval contains $y$ the total is at most $J\eta$.
For the first line use the lower estimate for $j$ alone.

Let $\pi$ be the sum of all alternative weights.
Increase $S$ until $\pi\le q$.
At the same time we may require
\begin{align}
 &q\,P_S(y,w)/p(y)\le \alpha
     &&(w\in\textstyle\bigcup_j A_j,\ u\le y\le\max I_J),
                                                            \label{eq:nsmall}\\
 &P_S(y,w)/p(y)\ge \tfrac34 \LL_{s_j}(w)
     &&(w\in A_j,\ y\in I_j).                              \label{eq:nbig}
\end{align}
Indeed $\max I_J/S\le s_J+1/n$ for large $S$,
and $q n^4\le n^{-9}$, so \eqref{eq:cap} and
\eqref{eq:nullconv} give \eqref{eq:nsmall}.
For \eqref{eq:nbig} use \eqref{eq:nullconv} and
continuity of the positive likelihoods on the compact
parameter set, with $y/S\to s_j$ uniformly on $I_j$.

\subsection{Replacing weights by copies}
Fix this finite $S$. There are now $N_*$ weighted rows.
For each $m$ use $\lfloor m\omega_h\rfloor$ identical copies
of alternative $h$. The number of true nulls is
$m_0=m-\sum_h\lfloor m\omega_h\rfloor$, so $m_0/m\to1-\pi$.
Writing $\nu(v)$ for the mass of type $v$, use $m_0\nu(v)+O(1)$
null observations of this type, rounding down and distributing
the remaining slots among the finitely many types.
Use the same $W$ and the same auxiliary normals for the
alternatives across $m$. At most one copy per row is lost, so
uniformly for $u\le y\le S$,
\begin{equation}\label{eq:round}
  0\le F(y,W)-\frac{N_1(y)}{M(y)}
         \le\frac{qN_*}{mp(S)}\ \longrightarrow\ 0 .
\end{equation}
Conditional on $W$ and the extra variables of the alternatives,
almost surely
\begin{equation}\label{eq:lln}
 \sup_{u\le y\le S}
 \left|\frac{N_0(y)}{mp(y)}
             -(1-\pi)\frac{P_S(y,W)}{p(y)}\right|
                             \longrightarrow 0.
\end{equation}
For clarity couple all $m$ by a sequence of independent
private normals for each vector type, using initial segments.
The strong law on a countable dense set of thresholds,
monotonicity and continuity of each conditional Gaussian
distribution give uniform convergence on the compact
interval. Division by $p(S)$ is harmless in this last limit.

Fix $j$ and restrict to $\cG\cap\{W\in A_j\}$.
Almost surely for all sufficiently large $m$ there is a
crossing in $I_j$ by \eqref{eq:hi} and \eqref{eq:round}.
For $u\le y<\min I_j$, \eqref{eq:lo}, \eqref{eq:nsmall} and
\eqref{eq:round}--\eqref{eq:lln} give
$N(y)/M(y)\le 1-9\alpha+\alpha+o(1)<1$ uniformly.
Equation \eqref{eq:rule} therefore puts $x_R$ in $I_j$.
By \eqref{eq:nbig} and \eqref{eq:lln}, since $\pi\le q\le1/3$,
\[
       \liminf_{m\to\infty}\FDP
          \ \ge\ \tfrac34 q(1-\pi)\LL_{s_j}(W)
          \ \ge\ \tfrac q2\,\LL_{s_j}(W).
\]
The $A_j$ are disjoint. Fatou's lemma under the original
standard Gaussian law of $W$ now yields
\begin{align*}
 \liminf_{m\to\infty}\FDR
  &\ge \frac q2\,\Prob(\cG)
           \sum_{j=1}^J \E_0[\LL_{s_j}(W)\ind_{\{W\in A_j\}}]\\
  &=\frac q2\,\Prob(\cG)\sum_{j=1}^J\cP_{s_j}(A_j)
      \ \ge\ \frac{9}{40}\,qJ .
\end{align*}
As $q\downarrow0$, $J/\log(1/q)\to 1/(7\cdot200\cdot13)$.
Since
\[
              \frac{9}{40\cdot7\cdot200\cdot13}>10^{-5},
\]
for all sufficiently small $q$ a finite model gives a
strict inequality in the lower bound of \eqref{eq:order}.

All the observations used here are jointly Gaussian and
the alternatives have positive means. Rounding down
preserves a true-null proportion at least $1-q$.
To obtain a positive definite correlation matrix in a
fixed finite example, replace its centered noise $Z-\mu$
by $\sqrt{1-\epsilon^2}(Z-\mu)+\epsilon E'$, with $E'$
an independent standard normal vector. The testing decisions
converge almost surely as $\epsilon\downarrow0$ because
the coordinates almost surely avoid all the finitely many
fixed cutoffs.
Bounded convergence preserves the lower bound up to an
arbitrarily small loss. This completes the proof of
Theorem~\ref{th:result}. \hfill$\square$

\section{Scope and checks on the limits}
The lower bound has three distinct size choices. First $q$
specifies the auxiliary Wigner experiment. Next, at that
fixed $q$, we choose the finite sets of centers, the balanced
rule for assigning classes, all maps $f$ and the spacing of
the levels before selecting the score parameter $S$.
The number of classes in Lemma~\ref{le:count} depends on $L$.
The number of normal variables $m_X'$ then grows with $S$
without increasing the number of maps.
Finally $m$ is chosen with all these parameters fixed.
In particular the uniform count approximation in
\eqref{eq:lln} needs no rate in the far Gaussian tail.

The proof allows very large dimensions and gives no quantitative
prediction for conventional testing levels. The perturbation
removes exact duplicates but gives no uniform positive lower
bound on the smallest eigenvalue as $q\downarrow0$.
The argument determines the order of the supremum. It leaves
open whether the ratio to $q\log(1/q)$ has a limit and, if so,
its value.

\paragraph{Research and verification disclosure.}
\Contributor{} selected the research question and directed
the project. OpenAI Codex and its delegated agents developed
the mathematical arguments, drafted the manuscript and
performed internal checks. These checks do not constitute
independent peer review.


\begin{thebibliography}{10}
\raggedright
\bibitem{BH}
Y.~Benjamini and Y.~Hochberg.
Controlling the false discovery rate: a practical and powerful
approach to multiple testing.
\emph{J. R. Stat. Soc. Ser. B} \textbf{57} (1995), 289--300.
\DOI{10.1111/j.2517-6161.1995.tb02031.x}.

\bibitem{Su}
W.~J.~Su.
The FDR-linking theorem. 2018. \arxiv{1812.08965}.

\bibitem{Dobriban}
E.~Dobriban.
The Benjamini--Hochberg procedure can fail to control the FDR for
correlated two-sided Gaussian tests. 2026. \arxiv{2607.12208v1}.

\bibitem{Lei}
L.~Lei.
How much can Gaussian dependence inflate the Benjamini--Hochberg
procedure's FDR? Version~4, 2026. \arxiv{2607.14812v4}.

\bibitem{Wei}
Z.~Wei.
Uniform FDR consistency of the Benjamini--Hochberg procedure
under Gaussian dependence. Version~2, 2026. \arxiv{2611.40273v2}.

\bibitem{Meng}
W.~Meng.
A uniform small-level bound for Gaussian Simes tests and the
worst false discovery rate with arbitrary alternatives. 2026.
\href{https://hexagonmath.org/2612.02723v1}{Hexagon 2612.02723v1}.

\bibitem{SK}
D.~Banerjee.
Fluctuation of the free energy of Sherrington--Kirkpatrick
model with Curie--Weiss interaction: the paramagnetic regime.
2019. \arxiv{1905.01554v2}.

\bibitem{Cycles}
D.~Banerjee and Z.~Ma.
Optimal hypothesis testing for stochastic block models with
growing degrees. 2017. \arxiv{1705.05305}.

\bibitem{Bipartite}
D.~Banerjee and Z.~Ma.
Asymptotic normality and analysis of variance of log-likelihood
ratios in spiked random matrix models. 2018. \arxiv{1804.00567}.

\bibitem{Wigner}
A.~El Alaoui, F.~Krzakala and M.~I.~Jordan.
Fundamental limits of detection in the spiked Wigner model.
2018. \arxiv{1806.09588}.
\end{thebibliography}
\end{document}